\documentclass[a4paper,11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype,booktabs,mathtools}
\usepackage[margin=26mm,top=26mm,bottom=25mm,footskip=13mm]{geometry}
\usepackage[table]{xcolor}
\definecolor{ink}{RGB}{21,59,89}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Sorting by length-weighted reversals for all exponents},pdfauthor={Atsuki Sato}}
\usepackage{fancyhdr}
\newtheoremstyle{result}{7pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{ink}}{.}{0.6em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink}Sorting by length-weighted reversals for all exponents\par}
  \vspace{0.5em}{\large Atsuki Sato\par}
\end{center}
\begin{abstract}
We determine the worst-case cost of sorting a permutation by reversals when reversing
$\ell$ entries costs $\ell^\alpha$. For every fixed $0<\alpha<1$, we improve the lower bound from $\Omega(n)$ to
$\Omega_\alpha(n\log n)$, matching the upper bound of Bender et al.
Our bounds are uniform in all $\alpha\ge0$, including exponents that vary with $n$.
A single random permutation attains the worst-case order simultaneously for all
exponents with probability $1-\exp(-\Omega(n))$.
The proof encodes reversals by their lengths and offsets from marked positions,
then applies the encoding to random restrictions of the input.
\end{abstract}

\noindent{\sffamily\bfseries Problem setting.}\quad
In one move, choose a contiguous interval of a permutation of $1,\ldots,n$ and
reverse it. A move of length $\ell\ge2$ costs $\ell^\alpha$. For example,
\[
  \underline{312}\,4 \ \xrightarrow{\ 3^\alpha\ }\ \underline{21}\,34 \ \xrightarrow{\ 2^\alpha\ }\ 1234.
\]
This sorting sequence costs $3^\alpha+2^\alpha$. Let $D_\alpha(\pi)$ be the minimum
total cost over all sequences sorting $\pi$, and let
$B_\alpha(n)=\max_{\pi\in S_n}D_\alpha(\pi)$.
How does $B_\alpha(n)$ grow with $n$ and $\alpha$?

\begin{theorem}[Uniform bounds]\label{main}
Let $\Pi_n$ be uniform on $S_n$. For $n\ge2$ and $\alpha\ge0$,
\[
  \boxed{\displaystyle B_\alpha(n)\asymp \E D_\alpha(\Pi_n)\asymp F_\alpha(n)}
\]
where both comparisons have absolute constants and
\[
 F_\alpha(n)=
 \begin{cases}
 n\!\left(1+\alpha\log n\min\!\left\{\log n,\dfrac{1}{1-\alpha}\right\}\right)
    & 0\le\alpha\le1,\\[6pt]
 n^\alpha\min\!\left\{\log n,\dfrac{1}{\alpha-1}\right\}^{\!2}
    & 1<\alpha\le2,\\[5pt]
 2^\alpha n^2 & \alpha>2.
 \end{cases}
\]
Here $\log=\log_2$ and $1/(1-\alpha)=+\infty$ at $\alpha=1$.
With probability $1-\exp(-\Omega(n))$, the same $\Pi_n$ satisfies
$D_\alpha(\Pi_n)\asymp F_\alpha(n)$ simultaneously for every $\alpha\ge0$.
\end{theorem}

\noindent{\sffamily\bfseries Consequences for fixed exponents.}\quad
The worst-case order is now determined across the entire range.
For $0<\alpha<1$, we raise the lower bound from $\Omega(n)$ to
$\Omega_\alpha(n\log n)$, closing the gap in \cite[Table~1]{bender}.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Fixed exponent & Worst-case cost & Matching bounds\\
\midrule
$\alpha=0$ & $\Theta(n)$ & Classical, see Section~\ref{wide}\\
\rowcolor{ink!7}
$\boldsymbol{0<\alpha<1}$ & $\boldsymbol{\Theta_\alpha(n\log n)}$ & \textbf{This work}\\
$\alpha=1$ & $\Theta(n\log^2 n)$ & Kozma \cite{kozma}\\
$1<\alpha<2$ & $\Theta_\alpha(n^\alpha)$ & Bender et al.\ \cite{bender}\\
$\alpha\ge2$ & $\Theta_\alpha(n^2)$ & Bender et al.\ \cite{bender}\\
\bottomrule
\end{tabular}
\end{center}
\noindent The distinction between fixed and varying exponents matters near zero and one.
The cost stays linear for $\alpha=O(1/\log n)$ and has order $n\log^2 n$
throughout $|\alpha-1|=O(1/\log n)$. For instance, at
$\alpha=1-1/\sqrt{\log n}$ it has the intermediate order $n(\log n)^{3/2}$.

\newpage
\section{Introduction}
A reversal of two adjacent entries costs a constant for any fixed exponent.
Writing down its position, however, can take $\log n$ bits. Charging this many
bits per move proves only a linear lower bound by counting permutations.
We show that the resulting permutation can be encoded using $n$ initial bits
and $O(\log\ell)$ additional bits per reversal of length $\ell$.
Since $\log\ell=O_\alpha(\ell^\alpha)$ for every fixed $\alpha>0$, this
immediately implies the lower bound in the highlighted row on page~1.

Bender et al.\ \cite{soda,bender} studied power costs for binary sequences
and permutations. Our inputs are unsigned permutations in a linear order.
Kozma \cite{kozma} established the sharp linear-weight bound by summing
entropy changes over windows of several sizes. We sum bounds for restrictions
to random subsets of the labels. This gives a different proof at $\alpha=1$
and retains the dependence on $\alpha$ on both sides of one.
All costs here count only the reversals. The time to find an optimal sequence
for a given input is a separate question.

\section{Describing a permutation by marked positions}
Put $g(0)=0$ and $g(k)=\lfloor\log k\rfloor$ for integers $k\ge1$.
The logarithmic cost of a sequence is $\sum_i g(\ell_i)$.
We use the commutation of disjoint and nested reversals, a property
also used for signed permutations by Bergeron et al.\ \cite[Section~4]{bergeron}.

\begin{lemma}[Encoding]\label{code}
Fix any starting row of $n$ distinct labels. Every endpoint reachable at logarithmic
cost $t$ admits a binary description of length at most $n+13t$.
The decoder needs only the starting row and the description.
\end{lemma}
\begin{proof}
Fix the desired endpoint. At each stage call a move \emph{feasible} if some
path to the endpoint with exactly the remaining logarithmic budget starts
with that move. Keep an ordered list of marks meeting every feasible interval.
Initially mark all $n$ positions from left to right. Repeated marks are allowed.
Stop as soon as the endpoint is reached.

Let $k$ be the first mark. If no feasible move contains $k$, write a zero and
discard that mark. Otherwise choose a feasible interval $I$ containing $k$.
Write a one, its length $\ell$, and the offset of $k$ from its left end.
Reverse $I$, subtract $g(\ell)$ from the budget and carry every mark along
with its entry. Prepend the two endpoints of $I$ to the mark list, left one first.

To check the invariant, let $J$ be feasible in the new row. If $J$ contains
an endpoint of $I$, it has a new mark. Otherwise $J$ is disjoint from $I$
or lies strictly inside it. In the disjoint case $J$ could have gone first,
so it retains an old mark. In the nested case reflect $J$ back through $I$ to
obtain $J'$. Reversing $J'$ and then $I$ gives the same row as reversing $I$
and then $J$. Indeed, if the initial block of $I$ is $XYZ$ with $Y$ the
block of $J'$, both orders give $\overline Z\,Y\,\overline X$, where a bar
denotes reversal. The cost is unchanged, so $J'$ was feasible and its mark
moves into $J$. This proves the invariant.

A nonnegative integer $k$ has a prefix code of length at most $2g(k)+3$. Encode zero by
a zero bit and a positive $k$ by a one bit, its parity bit and the code of
$\lfloor k/2\rfloor$. A move uses at most $4g(\ell)+7$ bits including its
directive. There are at most $t$ moves, each creating two marks. Thus at most
$n+2t$ marks can be discarded. A feasible continuation exists at every step,
so the encoder cannot run out of marks before finishing. The encoder need only show that a description exists. The decoder follows
the directives until the bits end. Its mark list identifies the left end
of each move from the transmitted offset. The total length is at most
$n+2t+4t+7t$.
\end{proof}
\newpage
\section{Hard orders and random restrictions}\label{restriction}
Fix any $m$ distinct labels and their desired order. Call an arrangement
\emph{hard} if every path to the desired order has logarithmic cost at least
$m g(m)/4096$. Call all other arrangements easy.

\begin{lemma}\label{hard}
For $m\ge2$ the easy fraction $q_m$ satisfies
$q_m\le 2^{-1-\lfloor m/64\rfloor}$.
\end{lemma}
\begin{proof}
If $m<64$, the threshold is below one and only the desired order is easy.
For $m\ge64$, read a sorting path backwards. A reversal is its own inverse,
so Lemma~\ref{code} gives at most $2^{m+13m g(m)/4096+1}$ easy orders.
The last $\lceil m/2\rceil$ factors of $m!$ are at least $2^{g(m)-1}$ each.
Since $g(m)\ge6$,
\[
 m+\frac{13m g(m)}{4096}+2+\frac{m}{64}
 \ \le\ \frac{m}{2}(g(m)-1)\ \le\ \log(m!).
\]
Dividing the count by $m!$ proves the claim.
\end{proof}

In particular, at least half of all inputs require logarithmic cost
$\Omega(n\log n)$. For $\alpha>0$ and $\ell\ge2$,
\begin{equation}\label{log}
 \alpha g(\ell)\le \frac{\ln(\ell^\alpha)}{\ln 2}\le 2\ell^\alpha .
\end{equation}
Thus the expected optimal cost is $\Omega(\alpha n\log n)$.
This already proves the needed lower bound for fixed $0<\alpha<1$.
For $\alpha$ close to one we must also account for the work that remains
after most of the input has been removed.

\subsection{Restricting a path}
For a set $S$ of labels write $\pi|_S$ for the subsequence retaining exactly $S$.
In every intermediate row of a sorting sequence the retained entries of
a reversed interval are consecutive in the restricted row. They reverse their
order, so projecting the moves gives a valid path from $\pi|_S$ to its
desired order. Moves of projected length zero or one cost zero under $g$.

Choose $S$ uniformly among the $m$-subsets, put $p=m/n$, and consider a
fixed move of length $\ell$. Its projected length $X$ satisfies
\[
  \E X=p\ell,\qquad
  \E[X(X-1)]=\ell(\ell-1)\frac{m(m-1)}{n(n-1)}\le(p\ell)^2 .
\]
These identities follow by counting retained labels and ordered pairs of
distinct retained labels. We have $g(X)\le X(X-1)$ and,
by \eqref{log} with $\alpha=1/4$, $g(X)\le8X^{1/4}$. By concavity,
\begin{equation}\label{psi}
 \E g(X)\le\psi(p\ell),\qquad
 \psi(x)=\min\{x^2,16x^{1/4}\}.
\end{equation}
We have left a factor of two in the second bound. The elementary inequality
$y^{1/4}\le x^{1/4}(1+y/x)$ for $x>0$, $y\ge0$ gives the same estimate.

For a path $P$ with lengths $\ell_i$ define
$R_m(P)=\sum_i\psi(m\ell_i/n)$. If an $r$ fraction of the $m$-subsets
give hard orders, every such path satisfies
\begin{equation}\label{proj}
 R_m(P)\ge r m g(m)/4096 .
\end{equation}
If we choose one path $P_\pi$ for each input, every fixed $S$ has a uniform
induced order under $\Pi_n$. Lemma~\ref{hard} gives
$\E R_m(P_{\Pi_n})\ge m g(m)/8192$ for every $2\le m\le n$.

\newpage
\section{Summing the cost over sample sizes}\label{scales}
The next argument applies either to paths chosen for uniform random inputs,
or to a single fixed path. In the latter case expectations are redundant.
Suppose that a random path $P$ satisfies
\begin{equation}\label{hyp}
 \E R_m(P)\ge m g(m)/32768\qquad(2\le m\le n).
\end{equation}
Write $C_\alpha(P)=\sum_i\ell_i^\alpha$. Put $k=\lfloor\log n\rfloor$ and
$M_\alpha(h)=\sum_{j=1}^h j\,2^{(1-\alpha)j}$.

\begin{lemma}\label{dyadic}
If \eqref{hyp} holds, then for $1/2\le\alpha\le3/2$,
\[
 n^\alpha M_\alpha(k)\le 10^7 \E C_\alpha(P).
\]
\end{lemma}
\begin{proof}
The relevant quantity for a move of length $\ell$ is $x=m\ell/n$, its
expected size after restriction. We first show that
$\psi(x)/x^\alpha$ sums to at most $160$ along any finite list of
successively doubled positive arguments. Define
\[
 H(x)=
 \begin{cases}
 160-8x^{1/4} & 0<x\le1,\\
 144x^{-1/4} & x>1.
 \end{cases}
\]
For $x\le1$ the ratio is at most $x^{1/4}$. If $2x\le1$ then
$H(x)-H(2x)\ge x^{1/4}$ since $2^{1/4}\ge9/8$.
If $x\le1<2x$ the drop is at least $152-144=8$.
For $x>1$ the ratio is at most $16x^{-1/4}$, and the drop is
$144(1-2^{-1/4})x^{-1/4}\ge16x^{-1/4}$.
Thus the sum telescopes and $0\le H(x)\le160$.

Apply \eqref{hyp} with $m=2^j$ for $1\le j\le k$ and multiply by
$(n/m)^\alpha$. For an individual path the contribution of one move is
\[
 \sum_{j=1}^k (n/2^j)^\alpha\psi(2^j\ell/n)
 =\ell^\alpha\sum_{j=1}^k
     \frac{\psi(2^j\ell/n)}{(2^j\ell/n)^\alpha}
 \le160\,\ell^\alpha.
\]
Summing over the moves and taking expectations proves the lemma, since
$160\cdot32768<10^7$.
\end{proof}

\subsection{Evaluating the geometric sum}
For $h=k$ or $k+1$ and $1/2\le\alpha\le2$ we have, uniformly,
\begin{equation}\label{geometric}
 n^\alpha M_\alpha(h)\asymp F_\alpha(n).
\end{equation}
Indeed, if $\delta=1-\alpha\ge0$, reverse the index to obtain
$2^{\delta h}\sum_{i=0}^{h-1}(h-i)2^{-\delta i}$.
The sum after the prefactor is comparable to
$h\min\{h,1/\delta\}$. For the lower bound retain
$0\le i<\min\{h/2,1/\delta\}$. For the upper bound replace $h-i$ by
$h$ and use both the number of terms and the geometric sum.
At $\delta=0$ the sum is exactly $h(h+1)/2$.
Here $n^\alpha 2^{\delta h}\asymp n$ and $\alpha\ge1/2$.

If $\delta=\alpha-1>0$, retain $1\le j\le\min\{h,1/\delta\}$ for the
lower bound. For the upper bound use $h(h+1)/2$ and
$\sum_{j\ge1}j2^{-\delta j}=2^{-\delta}/(1-2^{-\delta})^2$.
Since $1-2^{-\delta}\asymp\delta$ for $0<\delta\le1$, both estimates
give the claimed comparison.

\noindent Combining Lemma~\ref{dyadic} with \eqref{geometric} gives the desired
lower bound for $1/2\le\alpha\le3/2$. In particular, at $\alpha=1$ each
sample size $2^j$ contributes a lower bound proportional to $nj$ after
weighting. Their sum has order $n\log^2 n$. The telescoping estimate is
what allows these contributions to be added without counting a move too often.

\newpage
\section{Completing the bounds for the mean and worst case}\label{finish}
Choose a minimum-cost path for each permutation. Such a path exists.
Adjacent swaps suffice to sort, and each move costs at least one, so restricting
to paths no more expensive than a given sorting path leaves finitely many choices.
The maximum over input permutations is also attained.

\subsection{Lower bounds away from exponent one}
For $0\le\alpha\le1/2$, Lemma~\ref{hard} gives an expected logarithmic cost at least
$n g(n)/8192$. A move has logarithmic cost at most $g(n)$, so the expected
number of moves is $\Omega(n)$. Combining this with \eqref{log} gives
$\Omega(n(1+\alpha\log n))$, which suffices since $1/(1-\alpha)\le2$.

For $\alpha\ge3/2$, use $m=2$ in \eqref{hyp}. Since $\psi(x)\le x^2$,
$\E\sum_i\ell_i^2\gtrsim n^2$. For $3/2\le\alpha\le2$ multiply by
$n^{\alpha-2}$ and use $\ell_i\le n$. For $\alpha>2$ multiply by
$2^{\alpha-2}$ and use $\ell_i\ge2$. This gives $\E D_\alpha(\Pi_n)\gtrsim
F_\alpha(n)$ for all remaining exponents. The worst case is at least the mean.

\subsection{Binary grouping and adjacent swaps}
Let $h=\lfloor\log n\rfloor+1$, so $n<2^h\le2n$. Think of $2^h$ as the capacity
of the row. Unused space at the end costs nothing. For a subproblem of capacity
$2^r$, split its target row into two consecutive groups of capacity $2^{r-1}$.
Gather the entries of the first group before those of the second, then
sort each group recursively.

To gather, merge consecutive pairs of runs already grouped by destination,
starting with single entries. For a pair with group blocks $A_1 A_2 B_1 B_2$,
exchange $A_2$ and $B_1$ by reversing the two blocks separately and then their
union. Skip trivial moves. This preserves order within each group. We use the loose bound of six
reversals per merge to match the general procedure below. The capacity $2^t$ occurs at
$h-t+1$ recursion depths, with at most $2^{h-t}$ merges at each depth.
For $1/2\le\alpha\le2$ the total cost is at most
\[
  6\sum_{t=1}^{h}(h-t+1)2^{h-t}2^{\alpha t}
  =6\cdot 2^{\alpha h}\sum_{j=1}^{h}j\,2^{(1-\alpha)(j-1)}
  \lesssim F_\alpha(n)
\]
by \eqref{geometric}. For $\alpha>2$, at most $\binom n2$ adjacent swaps suffice.

\subsection{Many groups for small exponents}\label{wide}
Suppose $0\le\alpha\le1/2$. Take $d=\lfloor1/\alpha\rfloor$ if $\alpha>0$
and $d=h$ otherwise. Write $q=2^d$, so $q^\alpha\le2$. A subproblem of
capacity $s\le q$ can be sorted in cost at most $2s$ by repeatedly bringing
the next desired label to the front of the remaining suffix with one reversal.

For $s>q$ split the target into $q$ groups of capacity $s/q$. First group each
chunk of capacity $q$ at cost at most $2q$, using the same selection procedure
with the stable order by group as its target. Merge grouped chunks in pairs at
widths $w=q2^j$ for $1\le j\le\log(s/q)$. At each merge, move the next group
of the right chunk past the remaining groups of the left chunk, using the same
three-reversal exchange. At most $3q$ moves per pair suffice. At width $w$ the cost is
at most $(s/w)3q w^\alpha\le6s\,2^{-j/2}$. Hence grouping costs $O(s)$.
Recursing within groups gives $\lceil h/d\rceil=O(1+\alpha\log n)$ rounds
of cost $O(n)$ each, as required.

\newpage
\section{A single hard input for all exponents}\label{tail}
The uniform estimates so far allow the worst input to depend on the exponent.
We finish by showing that almost every permutation works for all exponents at once.

\begin{lemma}\label{allscales}
Except on a set of probability at most $4n\,2^{-\lfloor n/1920\rfloor}$,
a uniform permutation has the following property for every $2\le m\le n$.
More than one eighth of its $m$-label restrictions are hard.
\end{lemma}
\begin{proof}
Fix $m$ and put $b=\lfloor n/m\rfloor$. Independently of the permutation,
shuffle the labels and cut them into $b$ groups of $m$ labels, ignoring any
remainder. Let $X$ count the groups whose induced order is easy.
Each group is marginally a uniform $m$-subset.

Fix an input violating the property at this $m$. Its conditional expected
number of hard groups is at most $b/8$. Markov's inequality gives conditional
probability at least $1/4$ for the event $X\ge5b/6$.

Now fix the partition and draw the input uniformly. The relative orders
inside disjoint groups are independent and uniform, as is seen by generating
the input from independent continuous random keys.
With $u=\lfloor m/64\rfloor$ and $A=2^{2+u}$, Lemma~\ref{hard} yields
\[
  \E A^X=(1+(A-1)q_m)^b\le3^b .
\]
On the event $X\ge5b/6$, we have
\[
  (2+u)X\ \ge\ \frac{5}{6}(2+u)b
        \ \ge\ \frac85 b + \frac{(1+u)b}{15}
        \ \ge\ b\log 3+\frac{n}{1920}.
\]
The last step uses $3^5\le2^8$ and $n\le2mb\le128(1+u)b$.
Markov's inequality for $A^X$ therefore bounds the event probability by
$2^{-n/1920}$. Averaging over the partition and comparing with the first
conditional estimate bounds the failure probability at size $m$ by
$4\cdot2^{-n/1920}$. A union bound over $m$ proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Fix an input satisfying Lemma~\ref{allscales}. At $m=n$ the input itself is
hard. For each sorting path \eqref{proj} now gives \eqref{hyp} without taking
expectations. Thus the lower bounds in Sections~\ref{scales} and~\ref{finish}
hold path by path. The upper bounds apply to every input. The good event was
chosen before the path and the exponent, proving simultaneity.
For $n\ge122880$, the displayed failure bound is at most
$2^{-\lfloor n/3840\rfloor}$. Indeed $4n\le15360(k'+1)\le2^{k'}$
for $k'=\lfloor n/3840\rfloor\ge32$, by induction.
\end{proof}

\end{document}